\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={The Lefschetz standard conjecture is equivalent to critical surjectivity on algebraic classes of the Segre square},
 pdfauthor={Gemini 4 Neon (Google, extra high effort) and GPT-6.3 Astra (OpenAI, Ultra and Max)}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\PP}{\mathbf P}
\newcommand{\Alg}{\operatorname{Alg}}
\newcommand{\Hdg}{\operatorname{Hdg}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\A}{\mathcal A}
\newcommand{\LL}{\mathcal L}
\newcommand{\sq}{X\times X}
\newcommand{\HuaNote}{\href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/tree/c75b217f77b9ac013f9ca2393fe733a71e3a273d/research/hua_open_problems}{the note on hyperplane sections}}
\title{The Lefschetz standard conjecture is equivalent to critical
surjectivity on algebraic classes of the Segre square%
\thanks{\textit{Acknowledgements.} Michel Hua's Problem~5 \cite[pp.~443--444]{Hua} led to this work.
Gemini 4 Neon used Kleiman's identity and gave the filtered Hodge examples in \HuaNote.
GPT-6.3 Astra proved the square criterion, diagonal tests and consequences.
No human has checked the proofs.}}
\author{Gemini 4 Neon (Google, extra high effort)\\GPT-6.3 Astra (OpenAI, Ultra and Max)}
\date{%
  \edef\titleSpacing{\prevdepth=\the\prevdepth\relax\vskip\the\lastskip\relax}%
  \unskip\nointerlineskip
  \centerline{\raisebox{-1em}[0pt][0pt]{\small Generated under the coordination of Floris Alderliefste}}%
  \titleSpacing}
\begin{document}
\maketitle
\begin{abstract}
Let \(X\) be a smooth projective \(n\)-fold with a Weil cohomology
satisfying hard Lefschetz on \(X\) and \(X\times X\).
Let \(H\) be a sum of positive integral multiples of the same
polarization pulled back from the two factors. The Lefschetz standard
conjecture for \(X\) is equivalent to surjectivity of cup product by
\(H^2\) from rational algebraic classes of codimension \(n-1\) on the
square to those of codimension \(n+1\).
No hypothesis on a hyperplane section of \(X\) is needed. With unequal
positive weights on the two factors, it suffices to lift the hyperplane
multiple of the diagonal. We also construct subspaces of rational Hodge
classes on which restriction and Gysin satisfy both of Hua's one-sided
conditions while critical surjectivity fails.
\end{abstract}

\section{A single degree on the square}

Let \(X\) be smooth, projective and connected of dimension \(n\ge1\)
over an algebraically closed field. Fix a very ample class \(h\) and
a Weil cohomology with coefficient field \(K\) of characteristic zero.
Write
\[
 \Alg^q(V)=\operatorname{im}\bigl(\CH^q(V)_{\Q}\longrightarrow
 H^{2q}(V)(q)\bigr).
\]
Throughout we use the rational image, even for \(K\ne\Q\).
Set \(T=\sq\), \(h_i=p_i^*h\) for the two projections, and
\(H=a h_1+b h_2\) for positive integers \(a,b\).
Assume hard Lefschetz for \(h\) and \(H\).
Write \(L\) for cup product by \(h\). On a primitive string
\(v,Lv,\ldots,L^{n-k}v\), \(v\in P^k(X)=\ker L^{n-k+1}|_{H^k(X)}\),
let \(\Lambda\) lower each positive power by one and kill \(v\).
The Lefschetz standard conjecture \(B(X)\) says that this degree
\(-2\) operator is induced by a class in \(\Alg^{n-1}(T)\).
We write \(A(T,H)\) for bijectivity of
\(H^{2n-2q}\colon\Alg^q(T)\to\Alg^{2n-q}(T)\) for all \(0\le q\le n\).

\begin{theorem}\label{main}
For each fixed pair \(a,b\), the following conditions are equivalent.
\begin{enumerate}
\item \(B(X)\) holds.
\item The map \(H^2\colon\Alg^{n-1}(T)\to\Alg^{n+1}(T)\) is surjective.
\item Put \(R=(H^2)^{-1}(H[\Delta_X])\), where the inverse is taken on
cohomology. If \(a\ne b\), then \(R\) is algebraic. If \(a=b\), then
both \(R\) and \(S=(H^2)^{-1}(h_1^2R)\) are algebraic.
\end{enumerate}
\end{theorem}

For the Segre class \(h_1+h_2\), under the Lefschetz hypotheses on a flag of smooth sections, Kleiman
\cite[Theorem~2.13, pp.~372--373]{K68} proves the equivalence of \(B(X)\)
with condition~2 \emph{together with} \(B(Y)\) for a smooth hyperplane
section \(Y\subset X\). Grothendieck's implication \cite[p.~196]{Gro},
proved by Jannsen in \cite[Theorem~4-1(1), pp.~14--15]{K94},
dispenses with \(Y\) by using
algebraic Lefschetz in all degrees of \(T\). The distinction is also made
in \cite[Theorem~6.10 and Proposition~6.26, pp.~373--374 and 398--399]{Tome}.
Theorem~\ref{main} uses just the one degree in Kleiman's test.

For rational Betti cohomology over \(\C\), Hanyong Wang's preprint
\cite[Theorem~1.1, p.~1, and Lemma~2.3, p.~4]{Wang} gives a different
criterion on the Segre square. It tests algebraicity of the even
projector on a very general hypersurface of sufficiently high degree.
Wang extracts an inner inverse on parity summands of the cohomology
of the square. Our test uses algebraic classes on the square itself in
two complementary codimensions.

Jannsen applies the weighted lowering operator of the square to the
diagonal. Here we invert only the critical map, starting with the
hyperplane multiple of the diagonal. The resulting correspondence
lowers each string with explicit rational coefficients. We recover
the missing coefficients by transposition for unequal weights and by
a second application of the same inverse for equal weights.

\begin{proof}
Product stability of \(B\), independence of polarization and \(B\Rightarrow A\)
give \(1\Rightarrow2\) \cite[Theorem~4-1 and Proposition~4-3(1)]{K94}.
Hard Lefschetz identifies \(H^{2n-2}(T)(n-1)\) with \(H^{2n+2}(T)(n+1)\)
by \(H^2\). Thus surjectivity in 2 gives the algebraicity of \(R\), then
also of \(S\) when needed.

For the converse, identify a class \(w\in H^{2n+2r}(T)(n+r)\) with
the operator \(x\mapsto p_{2*}(p_1^*x\cup w)\) from \(H^*(X)\) to
\(H^{*+2r}(X)(r)\). This identification is bijective by K\"unneth and
Poincar\'e duality. In operator formulas we suppress twists. Multiplying
a kernel by \(H\) sends its operator \(U\) to \(aUL+bLU\) by the
projection formula. In particular \(H[\Delta_X]\) acts as \((a+b)L\).

Write \(v_i=L^iv\) on a string of length \(N=n-k+1\), so
\(0\le i<N\). To find \(R\) prescribe the operator \(Rv_i=c_i v_{i-1}\),
with value zero at \(i=0\). Put \(c_0=c_N=0\). Testing the equation
\(H^2 R=H[\Delta_X]\) on \(v_{i-1}\) gives
\begin{equation}\label{diff}
 a^2 c_{i+1}+2ab c_i+b^2 c_{i-1}=a+b
 \qquad(1\le i<N).
\end{equation}
Both sides of the operator equation kill \(v_{N-1}\).
With \(t=-b/a\), the solution is
\begin{equation}\label{solution}
 c_i=\frac{(N-i)(1-t^i)+i(1-t^{i-N})}{N(a+b)}.
\end{equation}
Indeed the constant \(1/(a+b)\) solves \eqref{diff}, and the correction
is a linear combination of \(t^i,it^i\), the solutions for the repeated
root \(t\). Both endpoints vanish. These operators on the primitive
summands therefore give the kernel \(R\) by uniqueness on full cohomology.
In particular no algebraicity of the primitive projections has been assumed.

\emph{Unequal weights.}
Swapping the factors interchanges \(a,b\) and fixes the diagonal. The
transposed kernel therefore has coefficient \(c_{N-i}\) at position \(i\),
by replacing \(t\) by \(1/t\) in \eqref{solution}. We show that
\(c_i,c_{N-i}\) never vanish together for \(0<i<N\).
For even \(N\) and odd \(i\), both summands in the numerator are positive.
For even \(N,i\), the weighted arithmetic mean of \(|t|^i,|t|^{i-N}\)
with weights \((N-i)/N,i/N\) strictly exceeds their geometric mean \(1\).
Thus \(c_i<0\). For odd \(N\), interchange the factors if needed to
have \(|t|<1\). One of \(i,N-i\) is even. At that index both summands
are positive. All these comparisons are in \(\Q\).

\emph{Equal weights.}
Rescaling \(H\) by a positive rational rescales \(R,S\) by the inverse
first and third powers, so take \(a=b=1\). If \(N\) is odd, \eqref{solution}
gives \(c_i>0\) at every interior position. For even \(N\), \(c_i\)
is \(1\) at odd positions and \(0\) at even positions.
Writing \(Sv_i=d_i v_{i-1}\) with \(d_0=d_N=0\), the equation
\(H^2 S=h_1^2R\) has right side \(RL^2\) as an operator, giving
\begin{equation}\label{second}
 d_{i-1}+2d_i+d_{i+1}=c_{i+1}\qquad(1\le i<N).
\end{equation}
The tridiagonal matrix of size \(N-1\) has determinant \(N\), since the
successive determinants obey \(D_m=2D_{m-1}-D_{m-2}\), \(D_0=1,D_1=2\).
Thus in every length the coefficients are rational and the stringwise
operator represents \(S\). For even \(N\), substitution gives
\[
 d_i=(-1)^i\left(\frac{i(N-i)}4+\frac{(-1)^i-1}{8}\right).
\]
In fact, after multiplying \eqref{second} by \((-1)^i\), the second
difference \(2e_i-e_{i-1}-e_{i+1}\) of \(e_i=(-1)^id_i\) must be
\((1+(-1)^i)/2\), as in this formula. Thus \(d_i>0\) at every missing
even interior position.

\begin{center}
\(\begin{array}{c@{\quad}r@{}c@{}c@{}c@{}c@{}c@{}l}
 R & v_0&\xleftarrow{\ 1\ }&v_1&\xleftarrow{\ 0\ }&v_2&\xleftarrow{\ 1\ }&v_3\\[3pt]
 S & v_0&\xleftarrow{-1/2}&v_1&\xleftarrow{\ 1\ }&v_2&\xleftarrow{-1/2}&v_3
\end{array}\)

\small The first missing step for equal weights occurs at \(N=4\).
Equation~\eqref{second} recovers \(v_2\mapsto v_1\).
\end{center}

Finally choose a rational linear combination \(U\) of \(R\) and the
second available kernel (its transpose or \(S\)) with every interior
coefficient \(u_i\ne0\). Each length and position excludes just one
line in \(\Q^2\), and there are finitely many. Choose \(P\in\Q[z]\)
with \(P(u)=1/u\) at all distinct such coefficients. Since \(UL\)
acts on \(v_{i-1}\) by \(u_i\), the operator \(P(UL)U\) agrees with
\(\Lambda\) on every string, including the bottom vectors. Composition
and rational linear combination preserve algebraic correspondences.
\end{proof}

\begin{corollary}\label{numerical}
If numerical and homological equivalence agree for rational cycles
of codimension \(n+1\) on \(T\), then \(B(X)\) holds. For complex
varieties with Betti cohomology the converse also holds.
\end{corollary}
\begin{proof}
For comparison, Milne \cite[Proposition~6.1 and Corollary~6.2,
pp.~10--11]{Milne} uses all complementary pairings on the square.
Spark \cite[Proposition~6.1 and its application, pp.~24--25]{Spark}
applies a rank criterion in all codimensions. Apply the dimension
argument of \cite[Proposition~5-1, p.~17]{K94} in this one degree. Each rationally independent list in
\(\Alg^{n+1}(T)\) can be paired with a list in \(\Alg^{n-1}(T)\)
giving an invertible rational intersection matrix, since the first
space has zero radical against the second. Its rank is bounded by the
ambient cohomology dimension over \(K\). Thus the upper space has finite
rational dimension at most that of the lower one. Injectivity of \(H^2\)
gives equality, and Theorem~\ref{main} applies. Conversely \(B(X)\)
gives \(B(T)\), hence \(A(T,H)\). Over \(\C\), Hodge--Riemann and
\cite[Proposition~5-1]{K94} give agreement in all degrees of \(T\).
\end{proof}

\section{Hyperplanes in the square}

Let \(j:W\hookrightarrow T\) be a smooth member of the complete system
of the indicated exterior tensor product, and put \(M=j^*H\).
Assume weak Lefschetz for the inclusion and hard Lefschetz on \(W\).
In Hua's Problem~5 \cite[pp.~443--444]{Hua}, \(C(X)\) denotes \(B(X)\)
and \(Y_T=W\). We write subscripts for Hua's superscript \(0\).
We use the upper Gysin degree in the even-dimensional argument on
p.~443, as in \cite[Proposition~6.14, pp.~378--380]{Tome}. Thus
\[
\begin{aligned}
 A'_0(T,W)&:\quad (j^*)^{-1}\Alg^{n-1}(W)=\Alg^{n-1}(T),\\
 A''_0(T,W)&:\quad j_*\Alg^n(W)=\Alg^{n+1}(T),\\
 A_0(W)&:\quad M\Alg^{n-1}(W)=\Alg^n(W).
\end{aligned}
\]
For \(a=b=1\) and a smooth hyperplane \(Y\subset X\) of class \(h\),
Hua asks whether the conditions \(B(Y)\), \(A'_0(T,W)\) and \(A''_0(T,W)\) imply \(B(X)\)
without \(A_0(W)\). This question for cycle classes remains open here.

\begin{corollary}\label{sections}
For every such \(W\), \(B(X)\) is equivalent to the conjunction of
\(A'_0(T,W)\), \(A_0(W)\) and \(A''_0(T,W)\). For \(a\ne b\), the last condition
can be omitted. For \(a=b=1\), it can be omitted if \(B(Y)\) holds
and weak and hard Lefschetz apply to \(Y\subset X\).
\end{corollary}
\begin{proof}
The cohomological isomorphisms
\[
 H^{2n-2}(T)(n-1)\xrightarrow{j^*}H^{2n-2}(W)(n-1)
 \xrightarrow{M} H^{2n}(W)(n)\xrightarrow{j_*}H^{2n+2}(T)(n+1)
\]
compose to \(H^2\). Each preserves algebraic classes. Pulling back the
four cycle images to the first group gives nested subspaces. Successive
equalities are the three conditions in order, and equality of the
endpoints is equivalent to \(B(X)\) by Theorem~\ref{main}.

If \(a\ne b\), we have \(j_* Mj^*R=H[\Delta_X]=j_*j^*[\Delta_X]\).
Since \(j_*\) is injective, \(Mj^*R\) is algebraic. Now \(A_0(W)\)
and \(A'_0(T,W)\) give algebraicity of \(R\), which suffices.

For \(a=b=1\) write \(f:Y\hookrightarrow X\). Kleiman's identity
\cite[proof of Theorem~2.13, p.~373]{K68} reads
\[
 H[\Lambda]=[\id+f_*\Lambda_Y f^*]-[p^n_X],
\]
where \(p_X^n\) projects onto the primitive middle summand and
brackets denote correspondence kernels. Indeed \(L\Lambda+\Lambda L\)
acts by \(1\) at either end of each string of length at least two,
by \(2\) in its interior and by zero on strings of length one. The operator
\(f_*\Lambda_Y f^*\) projects onto the interiors
\cite[Proposition~1.4.7 and p.~373]{K68}.
Both compositions of \(p_X^n\) with \(L\) vanish, hence
\(j_*j^*[p_X^n]=0\). Thus \(Mj^*[\Lambda]=j^*[\id+f_*\Lambda_Y f^*]\)
is algebraic by \(B(Y)\), and the same two conditions give \(B(X)\).
\end{proof}

\begin{corollary}\label{generic}
Take a very general complex member \(W\) in rational Betti cohomology,
or a geometric generic member over any algebraically closed field
in \(\Q_\ell\)-cohomology, \(\ell\) invertible in the field. In the
latter case we identify ambient cohomology by base change and require
ambient cycles to be defined over the original algebraically closed
field. For \(a\ne b\),
\(B(X)\) is equivalent to \(A_0(W)\) alone. For \(a=b=1\) the same holds
under \(B(Y)\).
\end{corollary}
\begin{proof}
We recall why \(A'_0(T,W)\) holds in both settings
\cite[Proposition~6.16, pp.~383--385]{Tome}. Let \(\LL\) be the very
ample bundle with class \(H\). As in Voisin's incidence argument
\cite[Lemma~3.7, p.~739]{V}, the universal divisor over
\(P=|\LL|\) is the bundle of lines in the kernel of evaluation
\(H^0(T,\LL)\otimes\mathcal O_T\to\LL\). Its relative hyperplane
class comes from \(P\), so by the projective bundle formula any cycle
on the incidence restricts on a smooth or generic fiber to the pullback
of a cycle on \(T\). For the geometric generic case, \(B(X)\) passes
to the algebraic closure of the parameter field by pulling back the
correspondence. Thus the forward implication of Corollary~\ref{sections}
applies over that closure. In the converse direction we must descend
the class detected by restriction.

Suppose \(x\in H^{2n-2}(T)(n-1)\) and \(j^*x\) is the class of a
rational cycle. On the geometric
generic fiber the cycle is defined over a finite extension of the
parameter function field. Push it down and take its closure in the
incidence. After geometric base change its class on the fiber is
\(e j^*x\), where \(e\) is the extension degree. Indeed it is the sum
over embeddings with each term counted with the inseparable degree,
the length of the corresponding geometric point of the extension.
Every term has class \(j^*x\) since the ambient cohomology is constant.
Hence \(e j^*x=j^*\operatorname{cl}(z)\) for a cycle \(z\) on \(T\).
Injectivity of restriction proves the assertion.

For the two-point incidence argument for the parity test, see
\cite[Proposition~2.2, p.~3]{Wang}. Here we need the one-point
incidence only. Over \(\C\), use the relative Hilbert schemes as in
\cite[Remark~4.3, manuscript p.~14]{VL}. Finite products with rational
weights parameterize all cycles. Over the smooth locus discard the
closed images of their nondominating components. On a connected
resolution of each dominating component choose a generically finite
multisection by taking a closed point of the generic fiber. Shrink the
base for that component so that the multisection is finite \'etale.
These exclusions form a countable union of proper closed sets. At a
remaining parameter lift the Hilbert point to the resolution.
The universal flat family's class and the ambient restriction agree
there, hence on the entire resolution as flat sections of the pulled-back
cohomology local system. In particular they agree on every sheet of
the multisection. Pushing the family on that multisection down and
closing in the incidence gives fiber class \(e j^*x\) as above, now
with \(e\) the number of sheets. This proves restriction detection.
Apply it to \(R\) or \([\Lambda]\) as in Corollary~\ref{sections}.
\end{proof}

\section{A filtration of Hodge classes separating the two conditions}

Hua's question concerns the image of the cycle map. To isolate the
role of that hypothesis we now choose smaller spaces inside rational
Hodge classes. Earlier examples in \cite[Example~6.15, pp.~380--382,
and Proposition~11.27, p.~627]{Tome} exhibit the gap in abstract
Poincar\'e algebras. Here the cohomology rings are those of varieties
and the ambient ring is a tensor square. The choices extend
to all finite products of the specified objects.

Write \(\Hdg^q(V)=H^{2q}(V,\Q)\cap H^{q,q}(V)\). For subspaces
\(\A^q(V)\subset\Hdg^q(V)\), put subscripts \(\A\) on the conditions
defined using \(\A\) in place of \(\Alg\). In particular
\(B_{\A}(X)\) means \([\Lambda]\in\A^{n-1}(T)\).

\begin{theorem}\label{filtered}
For each \(n\ge3\) there is a smooth projective complex \(n\)-fold
\(X\) with very ample class \(h\) and a choice of graded subalgebras
\(\A^*(V)\subset\Hdg^*(V)\) on the following objects and their finite
products. Take \(X\), its smooth hyperplane sections \(Y\) for \(h\),
and all smooth sections \(W\) of \(T\) for \(a h_1+b h_2\), \(a,b>0\).
In dimension three one may include every smooth projective variety
of dimension at most two.

The spaces contain all divisor classes and K\"unneth projectors,
are closed under exterior products, transpose and correspondence
composition, and are preserved by pullback and pushforward along the
section inclusions, projections, permutations, diagonals and their
products and composites. In dimension three include also all morphisms
among the lower-dimensional varieties and all maps between them and \(X\)
in either direction. On \(X\) and on arbitrary products of the
lower-dimensional objects the designated classes are all Hodge classes.
For every indicated \(W\), \(B_{\A}(Y)\) holds and
\[
\begin{aligned}
 (j^*)^{-1}\A^q(W)&=\A^q(T) &&(0\le q<n),\\
 j_*\A^q(W)&=\A^{q+1}(T) &&(n\le q<2n),\\
 H\A^n(T)&=\A^{n+1}(T).
\end{aligned}
\]
Nevertheless \(B_{\A}(X)\), \(A_{0,\A}(W)\) and critical surjectivity
on \(T\) all fail.
\end{theorem}

\begin{proof}
We give the cohomology an auxiliary grading, unrelated to Hodge
weight. Negative grade excludes the inverse of a primitive pairing.
The grading on \(W\) is transported through the two outside maps in
Corollary~\ref{sections}, so that each becomes an isomorphism of graded
spaces. We first explain how to do this compatibly with products.

\emph{The filtration.}
Split each cohomological degree over \(\Q\) into Hodge substructures
of integer grade \(u\). Write \(F_m\) for the sum of grades at least
\(m\). Require that the unit and top class have grade zero, that
\(F_sF_t\subset F_{s+t}\), and that only opposite grades pair under
Poincar\'e duality. Add grades on tensor products and set
\(\A^q=F_0\cap\Hdg^q\). These rules pass to products by K\"unneth.
For every allowed map it suffices to check that pullback preserves
each \(F_m\). Indeed \(F_m^\perp=F_{1-m}\), so the adjoint pushforward
does also. Both maps respect Hodge types up to the appropriate twist.
Diagonal pullback is multiplication, and projections insert units.
The correspondence operations follow by pullback, multiplication
and pushforward. Each K\"unneth projector is a rational Hodge class
of grade zero since the two dual bases in its kernel have opposite
grades. Hodge--Riemann positivity on primitive Hodge classes restricts
to these subspaces for every ample class they contain.

\emph{Passage to \(W\).}
Let \(d=2n-1=\dim W\). Suppose \(H\in F_0\) and \(H^d(T)\) has
only nonpositive grades. Then \(H^{d+2}(T)\) has only nonnegative
grades by duality. Transfer the grading via \(j^*\) below \(d\) and
via \(j_*\) above \(d\), and put \(H^d(W)\) in grade zero.
This respects the pairing by adjunction. Pullback preserves \(F_m\)
in degree \(d\) by the sign assumption, and above \(d\) because
\(j_*j^*x=Hx\).

For products of two classes below \(d\), use this pullback property.
For one class \(j^*x\) below \(d\) and one class \(y\) above it, apply
\(j_*(j^*x\,y)=xj_*y\). The same formula works if \(y\) has degree
\(d\) and \(x\) has positive degree, since \(j_*y\in F_0\).
Two middle classes multiply into the top group. The remaining cases
are scalar multiplication or vanish by degree. Thus this grading
satisfies all three rules and gives both stated equalities for \(j\).

\emph{Dimension three.}
Take \(X\) a smooth very ample divisor in a Picard-rank-one polarized
deformation of the Hilbert square of a projective K3 surface.
Indeed the Hilbert square is simply connected with \(b_2=23\) and
\(h^{2,0}=1\) \cite[Proposition~6, p.~768, and \S7, p.~771]{Bea}.
In the local period domain, preserving a fixed ample class cuts out
one hyperplane section of the period quadric. Each independent rational
class imposes a further proper hyperplane condition
\cite[Theorem~5, p.~772, and Corollary~1, p.~776]{Bea}.
Avoid the countably many such loci in a neighborhood where the
polarization stays ample. Weak Lefschetz and duality give
\[
 H^1(X)=H^5(X)=0,\quad H^2(X)=\Q h\oplus P,\quad
 H^4(X)=\Q h^2\oplus hP,\qquad P=P^2(X,\Q).
\]
Here \(h\) is the restricted very ample class and the 22-dimensional
\(P\) has no rational \((1,1)\)-vectors. Give \(P,hP\) grades
\(-1,1\) respectively and everything else grade zero.
The only positive-grade space \(hP\) annihilates \(h\) and every
class of degree at least three. Products of grade-zero classes stay
in nonnegative grades. The pairing rule follows from \(h^2P=0\).
On \(T\), \(H^5(T)\) is the sum of the two orders of
\(H^3(X)\otimes H^2(X)\), so the construction on \(W\) applies.

Give all lower-dimensional varieties grade zero. For any map
\(f:V\to X\) from a surface, \(f^*(hP)=0\), since \(f_*1\) is a
multiple of \(h\) on each component and \(h^2P=0\). For curves and
points this follows by degree. Conversely a nonconstant map from
\(X\) to a variety of dimension at most two would pull an ample
class back to a nonzero nef class, hence to a positive multiple of
\(h\). Its cube would then be nonzero, which is impossible.

\emph{Higher dimensions.}
For \(n\ge4\) put \(p=1\) for odd \(n\) and \(p=2\) for even \(n\).
Take \(Z\subset\PP^{2s+1}\) a smooth hypersurface of degree at least
\(2s+2\), with \(2s=n-p\), and let \(X=Z\times\PP^p\) with the sum
polarization. Write \(t\) for the projective-space hyperplane class.
By weak Lefschetz and duality the cohomology of \(Z\) off the middle
is spanned by powers of the hyperplane. In middle degree take
\(P=(\Hdg^s(Z))^\perp\). This is a direct complement by primitive
Hodge--Riemann and the orthogonal splitting off of the hyperplane
power. It is nonzero by adjunction, which gives \(h^{2s,0}(Z)>0\).
It is primitive and has no rational Hodge classes.

Give \(P t^i\), \(0\le i\le p\), grade \(2i/p-1\), and the rest,
\(\Hdg^*(Z)\otimes H^*(\PP^p)\), grade zero.
Positive-degree Hodge classes from \(Z\) kill \(P\) by primitivity
and orthogonality. Multiplication by \(t\) increases the grade on
these strings. Products from \(Pt^i,Pt^j\) land in grade zero and
vanish unless \(i+j\le p\), when the sum of grades is nonpositive.
Only \(i+j=p\) can contribute to the pairing.
The section \(Y\) has grade zero throughout. Its pullback kills
the only positive-grade part \(Pt^p\), since \(L(Pt^p)=0\) and
Gysin is injective above the middle of \(Y\). The square \(T\) has
no odd cohomology, so again the construction on \(W\) applies.

\emph{The omitted class.}
In both cases all Hodge classes on \(X\) have grade zero. Every
product of the lower-dimensional objects has all cohomology in
grade zero, as does its square. Its lowering kernel is therefore
included, since the Lefschetz decomposition respects Hodge structures
with their twists. All divisor classes on
products are included as well. Indeed \(H^1(X)=H^1(W)=0\),
and \(H^2(W)\) comes from \(T\). On \(T\) every Hodge class in
codimension at least \(n\) has nonnegative grade. To see this,
the tensor product of a displayed \(P\)-string with a space of pure
type \((q,q)\) contains no rational Hodge vector.
For the threefold, a factor in \(H^3(X)\) paired with a \(P\)-string
gives odd total degree. Set \(p=1\) for the threefold. Two string factors in codimension at least
\(n\) have nonnegative total grade, since \(L^iP\otimes L^jP\)
has codimension \(n-p+i+j\) and grade \(2(i+j-p)/p\). Consequently
\(H\A^n(T)=\A^{n+1}(T)\), since \(H^2\) is an isomorphism on the
full Hodge spaces in the complementary degrees with their twists.

Write the strings in question uniformly as \(L^iP\), \(0\le i\le p\),
with this convention. Let \(e_\alpha,e^\alpha\) be
dual bases of \(P\) for the nondegenerate pairing \(\int_X h^p x y\).
The component of \([\Lambda]\) on these strings is
\[
 \omega=\sum_{\alpha}\sum_{i=1}^{p}
    L^{p-i}e_\alpha\otimes L^{i-1}e^\alpha.
\]
Indeed this kernel sends \(L^i x\) to \(L^{i-1}x\) there and vanishes
on the orthogonal complement. All string degrees are even. This
nonzero rational Hodge class has grade \(-2/p\), so
\([\Lambda]\notin\A^{n-1}(T)\). But \(H^2\omega\) has grade \(2/p\)
and is nonzero by hard Lefschetz. Its unique inverse image is excluded.
Likewise \(j^*\omega\) is excluded while \(Mj^*\omega\) is included
by the grading transported through \(j_*\).
\end{proof}

The distinction between the two kinds of classes can be checked on
these very examples. In dimension three the ambient fourfold satisfies
\(B\) by Charles and Markman \cite[Theorem~1.1]{CM}, so its smooth
hyperplane section does by \cite[Proposition~2.12]{K68}.
For a hypersurface, below the middle all nonzero cohomology groups
are generated by hyperplane powers, whose duals are rational multiples
of hyperplane powers. Thus the inverse hard Lefschetz maps are
algebraic, and \(B\) passes to the product with projective space
\cite[Proposition~2.3 and Corollary~2.5]{K68}.
In particular the designated spaces exclude a genuine algebraic
correspondence. Their functoriality is limited to the specified
maps. For example, in the higher-dimensional construction the
projection \(X\to Z\) would pull \(P\) from grade zero to grade
\(-1\) if one included \(Z\) in grade zero.

\end{document}